\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}

\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathsf P}
\newcommand{\Qq}{\mathsf Q}
\title{Exponential and extremal Nishimori comparisons\\for binary Ising disorder}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 10, 2026 (version 2)}
\begin{document}
\maketitle
\begin{center}\small\href{https://doi.org/10.5281/zenodo.25042583}{doi:10.5281/zenodo.25042583}\end{center}
\begin{center}\small\href{https://doi.org/10.5281/zenodo.25041248}{Published version 1: doi:10.5281/zenodo.25041248}\end{center}

\begin{abstract}
In a finite zero-field Ising model with independent fair bond signs and fixed
positive magnitudes, the probability that every bond in any chosen set is
satisfied is at most its independent Nishimori value. We prove the same
comparison when centered disorder is reweighted by \(Z^n\) with real
\(0\le n\le1\). It reverses for \(1\le n\le2\) and for positive integers
\(n\), with exact equality at \(n=1\). The bounds give joint exponential
tests and control the event that all energies of disjoint cuts have
maximum absolute value. In the equal-magnitude model this gives all upper
orthants when each cut has at most three edges. Strictness away from
\(n=1\) is characterized by whether a tested edge belongs to a cycle.
For a straight seam of any fixed width in a full square-lattice rectangle,
every scalar absolute tail has this comparison at high temperature
for real \(n\) in any bounded interval, uniformly in the rectangle length.
It also holds at sufficiently low temperature under fair disorder.
For four rows, both scalar tails have the comparison at every temperature
for \(0\le n\le2\), for every assignment of the off-seam signs.
For five rows the same all-temperature comparison holds after averaging
exterior disorder, with conditional bounds in explicit temperature ranges.
\end{abstract}

\section{Satisfied bonds and cut energies}
Let \(G=(V,E)\) be a finite graph with free spins and zero external field.
Fix magnitudes \(a_e>0\). At finite inverse temperature \(\beta>0\), start
with independent fair signs \(J=(J_e)_{e\in E}\) and reweight their law by
\(Z(J)^n\) for a real \(n\), where
\[
 Z(J)=\sum_{\sigma\in\{-1,1\}^{V}}
 \exp\!\left(\beta\sum_{e=uv}a_eJ_e\sigma_u\sigma_v\right).
\]
Draw one Gibbs configuration at this same temperature and write
\(Y_e=J_e\sigma_u\sigma_v\) for the signed satisfaction of an edge.
Let \(\Qq_n\) be the law of \(Y\).
The reference law \(\Pp\) has independent signs \(Y_e\) with means
\(t_e=\tanh(\beta a_e)\). At \(n=0\) the disorder is fair and quenched.
At \(n=1\), \(\Qq_1=\Pp\) by the gauge calculation below, which is the
Nishimori product law \cite{nishimori}.
In what follows, the lower comparison range is \(n\in[0,1]\) and the
reverse range is \(n\in[1,2]\cup\{1,2,3,\ldots\}\).

\begin{theorem}\label{thm:signs}
For every \(F\subseteq E\) and real parameters \(s_e\ge0\),
\begin{align}
 \Qq_n(Y_e=1\text{ for all }e\in F)&\le \prod_{e\in F}\frac{1+t_e}{2}, \label{eq:orthant}\\
 \E_{\Qq_n}\exp\!\left(\sum_{e\in F}s_eY_e\right)
 &\le \prod_{e\in F}\frac{\cosh(\beta a_e+s_e)}{\cosh(\beta a_e)}. \label{eq:mgf}
\end{align}
The directions shown hold in the lower comparison range; both reverse in
the reverse range. Away from \(n=1\), \eqref{eq:orthant} is strict if and
only if \(F\) contains a nonbridge. For \eqref{eq:mgf} the same criterion
uses the edges with \(s_e>0\).
\end{theorem}

For a shore \(A\subset V\) use the edge cut \(C=\delta A\). Let
\(C_i=\delta A_i\) be nonempty pairwise edge-disjoint cuts, and put
\(B_i=\sum_{e\in C_i}a_eY_e\), \(X_i=|B_i|\), \(M_i=\sum_{e\in C_i}a_e\).
For nonnegative \(\lambda\) define
\[
 \psi_\lambda(x)=\frac{\cosh((\beta+\lambda)x)}{\cosh(\beta x)}.
\]

\begin{theorem}\label{thm:cuts}
In the lower comparison range,
\begin{align}
 \Qq_n(X_i=M_i\text{ for all }i)&\le \Pp(X_i=M_i\text{ for all }i), \label{eq:align}\\
 \E_{\Qq_n}\prod_i\psi_{\lambda_i}(X_i)&\le \E_{\Pp}\prod_i\psi_{\lambda_i}(X_i)
 \qquad(\lambda_i\ge0). \label{eq:cutmgf}
\end{align}
Both comparisons reverse in the reverse range. The strictness criterion
of Theorem~\ref{thm:signs} uses the union of the cuts tested, or the union
of cuts with \(\lambda_i>0\) in \eqref{eq:cutmgf}. If all magnitudes are
one and \(|C_i|\le3\) for each \(i\), \eqref{eq:align} gives the same
comparison for every upper orthant of the vector \((X_i)_i\).
\end{theorem}

At \(n=0\), the one- and two-edge local-energy upper bounds of
Kitatani, Nishimori and Aoki \cite{kitatani} and Okuyama and Ohzeki
\cite[Theorem~3.2]{okuyama} already imply \eqref{eq:orthant} on at most
two edges. Those pair estimates also imply the single-cut conclusion
for cuts of at most three unit edges: three signs agree exactly when
\((1+Y_1Y_2+Y_1Y_3+Y_2Y_3)/4=1\).
Theorems~\ref{thm:signs} and~\ref{thm:cuts} extend the comparison to
all-satisfied events on arbitrary edge sets, multiple absolute alignments and real
partition-function tilts. The law of the full absolute cut vector can
fail stochastic domination even for two size-two cuts
\cite[Section~2]{counter}. For a single cut, the unit size limit of
three is sharp, since \(\Qq_0(X\ge2)>\Pp(X\ge2)\) on the size-four
checkerboard cut of a square and on some planar size-four bonds
\cite[Sections~2--3]{counter}. In a fully occupied square-lattice strip
the result gives the scalar comparison on straight seams of widths two
and three. At \(\beta=0\) all displayed comparisons are equalities.

\section{The two noise steps}
With the exterior signs fixed, delete the edges \(F\) and let \(f\) be the
density of the vector \((\sigma_u\sigma_v)_{uv\in F}\) in the remaining
Gibbs law, relative to uniform measure \(m\) on the sign cube.
For a parameter vector \(t\) define the symmetric noise operator
\[
 (T_t f)(j)=\sum_y \prod_{e\in F}\frac{1+t_e y_e}{2}\,f(jy).
\]
Here multiplication is coordinatewise. These operators preserve
constants and satisfy \(T_aT_b=T_{ab}\).
Restoring \(F\) at signs \(j\) multiplies the exterior partition
function by \(\prod_{e\in F}\cosh(\beta a_e)\,(T_t f)(j)\).
The conditional density of \(Y_F=y\) relative to the product reference is
therefore
\begin{equation}
 \frac{\E_m[f(jy)(T_t f(j))^{n-1}]}{\E_m[(T_t f(j))^n]} .
 \label{eq:fiber}
\end{equation}
This follows by the Gibbs tilt at fixed \(j\), followed by the
conditional reweighting of \(j\) by \((T_t f(j))^n\).
At \(n=1\) the numerator and denominator are equal to one.
The calculation for signed probes also works with any exterior spin
Hamiltonian independent of the signs on \(F\).

For \(y\equiv+1\), write \(S=T_{\sqrt{t}}\) and \(g=Sf\).
When \(0\le n\le1\), the function \(x^{n-1}\) is convex and \(x^n\)
is concave on the positive half-line. Thus
\[
 \E_m[f(Sg)^{n-1}]\le \E_m[f\,S(g^{n-1})]
 =\E_m[g^n]\le \E_m[(Sg)^n].
\]
For \(1\le n\le2\) the convexities and inequalities reverse.
Every \(g(j)\) is positive, so these expressions include \(n=0\).
For \(n\ne1\) equality holds exactly when \(f\) is constant, because
\(S\) has full support, is invertible on the cube characters and at
least one of the two Jensen inequalities is strict for a nonconstant
argument. For \(n=0\), this is an instance of the positive-semidefinite
diversity bound of Leinster and Meckes \cite[Proposition~3]{leinster}.
One can also derive the fractional comparisons from that reciprocal
bound for \(f+\lambda\) using the integral representations of the
powers \(x^{n-1}\). The two noise steps give the direct proof needed here.

For a fixed exterior, this proves the orthant comparison for
\(n\in[0,2]\). For integer \(n\ge1\) in the unconditional zero-field
free model, gauge the full spin sample out of \(J\) to get
\[
 \frac{\Qq_n(y)}{\Pp(y)} =
 \frac{Z(y)^{n-1}}{\E_\Pp Z(Y)^{n-1}} .
\]
The high-temperature expansion of \(Z(y)\) is a positive constant times
\(\sum_{S\subseteq E:\,\partial S=\varnothing} t_S y_S\),
where \(t_S=\prod_{e\in S}t_e\), \(y_S=\prod_{e\in S}y_e\), and
\(\partial S\) is the set of vertices of odd degree. The integer power
has nonnegative coefficients in the same cube characters.
Conditioning on \(Y_F\equiv+1\) increases the expectation of every
character \(y_S\) from \(t_S\) to \(t_{S\setminus F}\). This proves the
reverse comparison. For integer \(n\ge2\), a circuit intersecting \(F\)
gives a strict term. If all tested edges are bridges, no even subgraph
uses an edge of \(F\), and equality holds. The exponential comparison
now follows in every claimed range by expanding
\(e^{s_eY_e}=e^{-s_e}(1+(e^{2s_e}-1)\mathbf1_{\{Y_e=1\}})\) and applying
the orthant bound term by term. The full set of strictly positive probes
has positive weight in this expansion.

To prove the bridge criterion in \(n\in[0,2]\), contract the connected
components of \(G\setminus F\), keeping the selected edges and their
labels. The resulting multigraph is a forest exactly when all selected
edges are bridges of \(G\). A circuit in the quotient lifts by paths
inside its components, and an original circuit containing a selected
edge contracts to a closed trail of distinct selected edges.
The exterior zero-field law allows independent spin flips in each
component. On a forest these flips realize every sign vector on the
selected edges, so \(f\) is uniform. When the quotient has a circuit,
the corresponding selected spin-product monomial has even endpoint
parity within each exterior component. With all exterior signs positive,
its expectation is strictly positive, since the high-temperature
numerator contains a positive term from joining the required endpoint
pairs within each component. Thus \(f\) is nonconstant for an exterior
sign assignment of positive probability under the finite reweighted
law, giving strictness. This completes Theorem~\ref{thm:signs}.

\section{Absolute tests}
For \(F=\bigcup_i C_i\), flipping the spins on \(A_i\) preserves the
exterior Hamiltonian and changes every selected spin product in \(C_i\)
while leaving those in the other selected cuts fixed. Hence the density
in \eqref{eq:fiber} relative to the product law is invariant under
flipping signs on any \(C_i\). The same invariance also follows from
the full gauge formula. Every sign vector giving simultaneous alignment
lies in the orbit of the all-positive one under these flips. Applying
\eqref{eq:orthant} to the union of the cuts proves \eqref{eq:align} and its
strictness criterion.

Under \(\Pp\), given an orbit under these flips, the orientations of
the nonzero \(B_i\) are independent, with positive-to-negative odds
\(e^{2\beta X_i}\). The density relative to \(\Pp\) is constant on each
orbit, so the same is true under \(\Qq_n\). The orientation probabilities
depend only on the absolute values, so they persist after conditioning
just on the vector of those values. For \(B_i=0\), the conditional
exponential factor equals one. Consequently under either law the
conditional expectation of \(\exp(\sum_i\lambda_i B_i)\) given the
absolute values equals \(\prod_i\psi_{\lambda_i}(X_i)\).
Equation~\eqref{eq:mgf} with \(s_e=\lambda_i a_e\) on \(C_i\) proves
\eqref{eq:cutmgf}. Finally, for up to three unit edges there is only
one nontrivial threshold on each absolute sum, namely alignment.
Applying \eqref{eq:align} to any subcollection proves the last assertion.

\section{Straight seams at high temperature}
For a fully occupied square-lattice rectangle, the first contribution
comes from the unit plaquettes crossing the seam. This gives the
scalar comparison even at nonextremal thresholds and extends the
comparison in this regime to every real tilt.

\begin{theorem}\label{thm:strip}
Fix the width \(w\ge2\) and a real bound \(M\ge1\). In a finite
\(w\)-row square-lattice rectangle with all unit-magnitude bonds present,
let \(C\) be the seam between consecutive columns. Put \(t=\tanh\beta\)
and \(D=\{|\sum_{e\in C}Y_e|\ge b\}\). For any nontrivial threshold
\(b\) and real \(|n|\le M\),
\[
 \Qq_n(D)-\Pp(D)=(n-1)\big[c_{w,b}t^6+O_{w,M}(t^7)\big],
 \qquad
 c_{w,b}=\frac{1}{w}\E_0[(B^2-w)\mathbf1_D]>0,
\]
where \(B=\sum_{e\in C}Y_e\) and \(\E_0\) averages independent fair
signs on the seam. The expansion holds even conditionally on all
exterior disorder, uniformly in length, seam position and threshold.
Thus for sufficiently small \(t>0\) the inequality is strict in the
appropriate direction for every \(n\ne1\) in this interval.
At width four, both nontrivial thresholds have \(c_{4,b}=3/8\).
\end{theorem}

\begin{proof}
After deleting the seam, the shores are independent at fixed exterior
couplings. The coefficient \(a_A\) of the character \(x_A\) in their
spin-product density \(f\) is the product of the boundary spin moments
on the two shores. Odd coefficients vanish. To compute the first-order
terms on one shore, condition on its next column, when present.
The boundary column has at most \(2w-1\) factors of the form
\(1+t v_i\sigma_i\sigma_{i+1}\) for vertical signs \(v_i\) and
\(1+t h_i u_i\sigma_i\) for horizontal signs \(h_i\) and conditioned
spins \(u_i\). Its normalization relative to uniform signs is
\(1+O_w(t^2)\). For a nonempty even \(A\), character orthogonality
gives first-order term \(tv_i\) when \(A=\{i,i+1\}\) and zero otherwise.
Every remainder is \(O_w(t^2)\) by bounding the finite product
expansion, uniformly in all conditioned spins and coupling signs.
Averaging over the next column preserves the uniform estimates.
Consequently \(a_{\{i,i+1\}}=t^2 v_i^-v_i^++O_w(t^3)\) and all other
nonempty even coefficients are \(O_w(t^4)\).

Write \(T_t f=1+H\). Its character coefficients are \(t^{|A|}a_A\),
so \(\E_m H=0\) and \(\|H\|_\infty=O_w(t^4)\).
Apply Taylor's formula to both powers of \(1+H\) in \eqref{eq:fiber}.
The second derivatives of powers \(n-1\) and \(n\) are bounded by
a constant depending on \(M\) times \(|n-1|\) for \(|H|\le1/2\).
The remainders are \(O_{w,M}(|n-1|t^8)\), since
\(\E_m f(jy)=1\). Character orthogonality gives the density ratio
\[
 1+(n-1)\left(\sum_{A\ne\varnothing}t^{|A|}a_A^2y_A
                     +O_{w,M}(t^8)\right)
 =1+(n-1)\left(t^6\sum_{i<w}y_i y_{i+1}+O_{w,M}(t^7)\right).
\]
On this fixed cube the reference expectation of any bounded function
differs from its fair-sign expectation by \(O_w(t)\) times its
supremum norm. Thus the leading coefficient for the tail is
\(\E_0[\mathbf1_D\sum_{i<w}Y_iY_{i+1}]\).
By exchangeability and \(B^2-w=2\sum_{i<j}Y_iY_j\), this equals
\(c_{w,b}\). It is positive because the values of \(B^2\) on \(D\)
are strictly greater than those on its complement and \(\E_0 B^2=w\).
There are only finitely many distinct nontrivial tails at fixed width,
so one interval of small \(t\) works for them all.
For \(w=4\), the fair probabilities at absolute sums \(0,2,4\)
are \(6/16,8/16,2/16\), giving \(3/8\) in both cases.
The exterior-conditional expansion is uniform, so averaging over the
exterior under the tilted disorder preserves it.
\end{proof}

\section{Four-row rectangles and fair disorder at low temperature}
For width four, let \(D_0=\{B=0\}\), \(G=T_tf\), and
\(N(j)=\E_{\Pp}[f(jY)\mid D_0]\). Write \(u=t^2\), \(k=j_{1234}\),
\(V=\sum_{i<l}a_{il}j_i j_l\), and \(b=a_{1234}\).
The six balanced product-law vectors have equal probabilities,
pair moments \(-1/3\), and four-sign moment one. Hence
\(G=1+uV+u^2bk\) and \(N=1-V/3+bk\). By \eqref{eq:fiber},
the ratio of the two balanced probabilities minus one has the sign
of \(\E_m[(N-G)G^{n-1}]\).

On either deleted shore condition on all spins except the two
corners. Their signed vertical products are conditionally independent.
For a corner with vertical bond sign \(v\) and horizontal bond sign
\(h\), the mean of the unsigned spin product is
\(v\tanh(2\beta)\mathbf1_{\{vs=hr\}}\), where \(s,r\) are its
vertical and horizontal neighbors. Without a horizontal bond its
mean is \(vt\). The two corner conditions involve disjoint neighbor
pairs and hold together with positive probability. The four-spin
moment therefore has the product sign of the two outer pair
moments and positive magnitude at most either pair magnitude.
Multiplying the shore moments and relabeling the uniform integration
variable \(j\) by fixed coordinate signs gives
\[
 0<b\le\min(a,c)\le1,\qquad a=a_{12},\quad c=a_{34}.
\]

Put \(C_k=1+1/(3u)+bk(1+u/3)>0\). Then
\(N/G=-1/(3u)+C_k/G\).
With \(X=j_1j_2\), the conditional mean of \(V\) given \(k,X\) is
\((a+kc)X\). The signs \(k,X\) are uniform and independent,
so reciprocal Jensen gives
\[
 \E_m[1/G\mid k]\ \ge\
 \frac{1+u^2bk}{(1+u^2bk)^2-u^2(a+kc)^2}.
\]
The denominator is positive, being the product of the two positive
conditional means. For \(k=+1\) use \(a+c\ge2b\), and for \(k=-1\)
drop the square of \(a-c\) from the subtracted term. With \(A=1+u^2b\),
\[
 \E_m[N/G]\ \ge R_*=-\frac1{3u}
 +\frac12\left(\frac{C_+ A}{A^2-4u^2b^2}+\frac{C_-}{1-u^2b}\right).
\]
The difference \(R_*-1\) equals
\[
 \frac{b^2u[2+3u+3u^3+b(3u^5-15u^3-2u^2+6u)]}
      {3(1-bu^2)(1-2bu+bu^2)(1+2bu+bu^2)}.
\]
The denominator is positive for \(0<u<1\), \(0<b\le1\).
The bracket is affine in \(b\) and has values \(2+3u+3u^3\) and
\((1-u^2)(2+9u-3u^3)\) at the two endpoints. Both are positive.

This proof applies also to \((f+\lambda)/(1+\lambda)\) for every
\(\lambda\ge0\), since it just scales the nonconstant coefficients
by \(1/(1+\lambda)\). Thus
\(\E_m[(N-G)/(G+\lambda)]>0\). For \(0<n<1\),
the integral representation of \(x^{n-1}\) as a positive constant
times \(\int_0^\infty\lambda^{n-1}/(x+\lambda)\,d\lambda\)
gives a positive sign for the balanced mass difference. At \(n=0\)
take \(\lambda=0\). For \(1<n<2\) use the representation
of \(x^{n-1}\) with integrand \(\lambda^{n-2}x/(x+\lambda)\).
Since \(\E_m(N-G)=0\), its weighted expectation is negative.
At \(n=2\), orthogonality gives
\[
 \E_m[(N-G)G]=-u(1/3+u)\sum_{i<l}a_{il}^2+u^2(1-u^2)b^2<0,
\]
using \(a^2+c^2\ge2b^2\).
Taking complements gives the interior upper tail at every \(0<t<1\),
at fixed exterior signs. The alignment tail follows strictly from
the all-positive test because \(a\ne0\) and \(f\) is invariant under
the simultaneous flip. At \(n=1\) both tails coincide with the
product-law tails.

Next fix any width \(w\ge2\) and take \(n=0\). Set
\(L=2w+\lfloor w/2\rfloor+1\) and \(c_w=2^{-6wL}\). We claim
\(\Qq_0(|B|=w\bmod 2)\ge c_w\). Prescribe all bonds positive in the
block of up to \(L\) nearest columns on each side, except for
alternating signs on the seam beginning with plus. The at most
\(4wL\) prescribed signs occur with probability at least \(2^{-4wL}\).
Fix the remaining signs and all spins outside the block. A block
ground state has at most \(2w+\lfloor w/2\rfloor\) unsatisfied
bonds incident to the block, by comparison with constant spins.
Any band meeting the exterior has \(L\) columns. In every ground
state it therefore contains a uniform column, since otherwise there
would be an unsatisfied vertical bond in each column.

Freeze one such uniform column on each band meeting the exterior
and all spins farther out. Between two frozen columns, each
horizontal row path whose sign product disagrees with the two
fixed endpoint spins requires an unsatisfied bond. Taking the
intervening shore spins equal to their respective frozen values
attains this lower bound and gives \(|B|=w\bmod 2\).
If either shore ends freely, the seam plaquettes on disjoint row
pairs \((1,2),(3,4),\ldots\) each require an unsatisfied bond.
Constant spins on each shore, chosen to satisfy the majority of seam
signs, attain this lower bound and again give \(|B|=w\bmod 2\).
Thus a ground-state assignment with the desired seam energy exists.
Its conditional Gibbs probability is at least \(2^{-2wL}\), the
reciprocal of an upper bound on the number of block configurations.
Averaging proves the claim. Under \(\Pp\), the probability of missing
any nontrivial upper tail is at most \(w(1-t)/2\), since missing
the tail requires some negative sign. Hence all tails are strictly
smaller under the fair-disorder law when \(w(1-t)/2<c_w\), uniformly
in rectangle length and seam position.

\section{Straight seams of width five}\label{sec:width-five}

\begin{theorem}\label{thm:width-five}
In a fully occupied, free, five-row square-lattice rectangle with unit
magnitudes, let \(B\) be the energy of any straight seam between consecutive
columns. For every \(0<t=\tanh\beta<1\), the two nontrivial upper tails of
\(|B|\) under \(\Qq_n\) are strictly smaller than under \(\Pp\) for
\(0\le n<1\), equal for \(n=1\), and strictly larger for \(1<n\le2\).
\end{theorem}

By the alignment theorem it suffices to compare the probability of
\(D=\{|B|=1\}\). Put \(u=t^2\), \(h=2t/(1+u)\). At fixed exterior signs,
delete the seam and let \(a_A\) be the Walsh coefficient on \(A\) of its
spin-product density \(f\). This is the product of the corresponding
boundary-spin moments on the two independent shores. Odd coefficients
vanish. For uniform seam signs \(j\), set
\[
 V=\sum_{|A|=2}a_Aj_A,\qquad W=\sum_{|A|=4}a_Aj_A,\qquad
 S_d=\sum_{|A|=d}a_A^2,\qquad G=1+uV+u^2W.
\]
The two even moments of \(\Pp(\cdot\mid D)\) are \(-1/5\) on pairs and
\(1/5\) on quadruples. With three plus signs, their sums are the
coefficients of \(x^2,x^4\) in \((1+x)^3(1-x)^2\), and global reversal
preserves them. Hence \(N=\E_{\Pp}[f(jY)\mid D]=1-V/5+W/5\).

Let \(\nu_n\) denote the product of the \emph{separate} disorder laws on
the two shores tilted by \(Z_L^n,Z_R^n\), together with independent
uniform \(j\). The identity \(Z=Z_LZ_R(\cosh\beta)^5G\) gives
\[
 \frac{\Qq_n(D)}{\Pp(D)}
 =\frac{\E_{\nu_n}[NG^{n-1}]}{\E_{\nu_n}[G^n]},\qquad
 \E_{\nu_n}N=\E_{\nu_n}G=1,\qquad
 \E_{\nu_n}[NG]=1-\tfrac u5\E_{\nu_n}[S_2-uS_4].
 \tag{A}\label{eq:five-mixture}
\]
Here \(N\ge0\). If \(\E_{\nu_n}[S_2-uS_4]>0\), Jensen's inequality under
the probability law with density \(N\) gives
\(\E_{\nu_n}[NG^{n-1}]\ge(\E_{\nu_n}NG)^{n-1}>1\) for \(0\le n<1\);
the denominator is at most one. Both inequalities reverse for \(1<n\le2\).
The same test works at fixed exterior whenever \(S_2>uS_4\).

\paragraph{Two corner bounds.}
At a boundary corner with spin \(\sigma\), vertical neighbor \(s\) and bond
sign \(v\), the conditional mean of \(v\sigma s\) is \(h\) times the
indicator that the two signed neighbors agree. On a single-column shore
it equals \(t\). In particular it is nonnegative and has positive mean.
At the opposite corner the magnitude of the conditional spin mean is at
most \(h\). The two corners are independent given all other spins.
Therefore the magnitude of a quadruple moment containing pair \(12\) is
at most that of the \(12\) moment. If it also contains corner 5, integrating
that corner gains another factor \(h\). The reflected bounds use pair
\(45\). The quadruples \(1234,2345\) each use one outer pair. The
quadruples \(1235,1345\) gain \(h\) on each shore, and \(1245\) gains
that factor against either outer pair. Consequently
\[
 S_4\le(1+\tfrac32 h^4)(a_{12}^2+a_{45}^2)
      \le(1+\tfrac32 h^4)S_2.
\]
Here \(S_2>0\) since \(a_{12}\ne0\). Write
\(u_0=117/250,\ u_1=1/2,\ u_2=27/50\).
Both \(u,h\) increase with \(t\); at \(u=u_0\),
\(u(1+3h^4/2)=4524931326357/4535281680250<1\).
This proves the assertion for \(u\le u_0\).

\paragraph{A quadratic comparison on the sign cube.}
Even functions live on the five-cube modulo global reversal. On this
group of order 16 let \(U\) be the translation operator with multipliers
\(1,-1/(5u),1/(5u^2)\) on degrees \(0,2,4\), respectively. Then \(N=UG\).
The weights on the five single flips and ten double flips are
\[
 k_1=-\frac{(1-u)(5u+3)}{80u^2},\quad
 k_2=\frac{5u^2+2u+1}{80u^2},\quad
 K(u)=|k_1|/k_2 .
\]
Indeed their inverse Walsh weights are
\([1-e_2/(5u)+e_4/(5u^2)]/16\), where the elementary symmetric
polynomials \((e_2,e_4)\) equal \((2,-3)\) and \((-2,1)\), respectively.
All weights, including the identity, sum to one. For any function \(g\),
the sum over single flips \(z\) of \(\E_j[(g(jz)-g(j))^2]\) is at most
the corresponding sum over double flips. On a character of even degree
\(d\), the two numbers of sign-changing flips are \(d\) and
\(d(5-d)\ge d\).

For \(q=n-1\ne0\) define
\[
 E_q(a,b)=\frac{(a-b)(a^q-b^q)}q,\quad
 H_n(a)=\frac{a^{n/2}-1}{n/2},\quad
 T(x)=\frac{\sinh x}{x},
\]
with the continuous definitions \(H_0(a)=\log a,\ T(0)=1\).
Symmetrizing each translation with its inverse shows that
\(-2\E_j[(N-G)G^q]/q\) is the sum over the flips of their weights times
\(\E_j E_q(G(jz),G(j))\). For \(x=|\log(a/b)|/2\) the identity
\[
 E_q(a,b)=(H_n(a)-H_n(b))^2
 \frac{T(x)T(qx)}{T(nx/2)^2}
\]
follows from the hyperbolic difference formula. The factor is at least
one, since \(\log T\) is convex
(\((\log T)''=x^{-2}-(\sinh x)^{-2}\ge0\)).
It decreases in \(q\in[-1,1]\) at fixed \(x\): its logarithmic
derivative is \(x[(\log T)'(qx)-(\log T)'((q+1)x/2)]\le0\).
For a single flip, \(x\le\beta\), termwise in the positive product
kernel defining \(G=T_t f\). Thus the quadratic comparison applied to
\(H_n(G)\) proves the desired strict sign whenever \(K(u)C<1\), where
\(C\) bounds the factor on single flips. Strictness follows because
the double flips generate the group and \(G\) is nonconstant.

At \(n=0,1/2,1\) the factors are, respectively,
\(T(x)^2,\ \cosh(x/2)\cosh^2(x/4),\ (x/2)\coth(x/2)\); all increase in
\(x\). The following three ranges suffice.
\begin{itemize}
\item For \(u\ge u_2\) every \(n\in[0,2]\) works. The condition with
\(C=T(\beta)^2\) reduces to
\((\operatorname{atanh}(t)/t)^2>(5u+3)/(5u^2+2u+1)\).
Its left side increases and its right side decreases. At \(u=u_2\) it
holds already with \(\operatorname{atanh}(t)/t\) replaced by
\(\sum_{k=0}^4u^k/(2k+1)\).
\item For \(u_1\le u\le u_2\), every \(n\ge1/2\) in the stated range
works. The decreasing \(K(u)\) is at most \(11/13\), and
\(\cosh(\beta/2)=\sqrt{(1+(1-u)^{-1/2})/2}<223/200\). Thus
\(C\le(223/200)(423/400)<13/11\).
\item For \(u_0\le u\le u_1\), every \(n\ge1\) in the stated range
works. Here \(\beta<89/100\), since \(\sinh(89/100)>1\).
Using \(z\coth z\le1+z^2/3\), which follows by multiplying by \(\sinh z\)
and comparing power series, gives
\(K(u)C\le K(u_0)(1+(89/100)^2/12)=1514200877/1515560000<1\).
\end{itemize}
At \(n=1\), equality follows directly from \eqref{eq:five-mixture}.

\paragraph{Averaging the remaining tilts.}
It remains to treat \(u_0\le u\le u_1,\ 0\le n\le1\), and
\(u_1\le u\le u_2,\ 0\le n\le1/2\). On one shore let \(L\) be a
lower bound for the mean square of any adjacent-pair moment, and \(A\)
an upper bound for that of either outer pair, under that shore's
\(Z^n\)-tilted law. Independence of shores and the above corner bounds give
\[
 \E_{\nu_n}S_2\ge4L^2,\qquad \E_{\nu_n}S_4\le(2+3h^4)A^2. \tag{B}
\]

Delete a vertical edge with endpoint correlation \(x\) in the remaining
Gibbs law. Restoring its sign \(k\) gives moment \((x+kt)/(1+ktx)\),
and the two signs have weights proportional to \((1+ktx)^n\).
We can take \(x\ge0\) by relabeling \(k\). The larger square occurs
at \(k=+1\). At \(n=0\) the averaged square is at least
\(m=(6-u-u^{-1})/8\) for \(u\ge1/3\):
writing \(z=x^2\), its excess over \(u\) equals
\(z(1-u)(1-3u+u(1+u)z)/(1-uz)^2\), minimized at
\(z=(3u-1)/(u(3-u))\). At \(n=1\) the mean square is at least \(u\)
by Cauchy--Schwarz, since the signed first moment is \(t\).
The bias of the two weights is \(\tanh(n\operatorname{atanh}(tx))\ge n tx\)
for \(0\le n\le1\), by concavity of \(\tanh\). The mean square is affine
in this bias. We can therefore take \(L=(1-n)m+nu\).

For an outer edge first delete its corner, with vertical and horizontal
neighbors \(s,r\). If the shore has one column its outer squared moment
is \(u\). Otherwise put \(c=|\langle sr\rangle|\le h\), since after
deletion \(r\) has degree at most two. Summing the corner spin shows that
the two possible outer squared moments are \(u(1\pm c)^2/(1\pm uc)^2\),
with weights proportional to \((1\pm uc)^n\). The larger uses the plus
sign. At \(n=0\) their weighted mean is at most \(u\): its excess is
\[
 \frac{c^2u(1-u)[1-3u+c^2u^2(1+u)]}{(1-u^2c^2)^2}\le0,
\]
because the bracket is at most \((u-1)(u^2+2u-1)\) and
\(u\ge u_0>\sqrt2-1\). At \(n=1\) the mean is
\(u[1+(1-u)^2c^2/(1-u^2c^2)]\le u(1+d)\), where
\[
 d=\frac{4u(1-u)}{4u^2+3u+1}.
\]
For \(0\le n\le1\) the bias is at most
\(uc\min(1,n b)\), where \(b=1+u^2/[3(1-u^2)]\): use
\(\tanh(ny)\le ny\) and the series bound
\(\operatorname{atanh}(z)/z\le1+z^2/[3(1-z^2)]\).
Interpolating the two means therefore gives
\(A=u[1+d\min(1,nb)]\).

For \(u_0\le u\le u_1\), the bounds
\(m/u\ge7/8,\ d\le5/16,\ b\le10/9\) follow by substitution:
\(m/u\) and \(d\) decrease here and \(b\) increases.
The resulting bound
\[
 \frac AL\le
 \frac{1+(5/16)\min(1,10n/9)}{7/8+n/8}\le\frac43
\]
is checked at \(n=0,9/10,1\), since each piece is fractional linear.
As \(h^2\le8/9\), \(u(2+3h^4)(4/3)^2\le944/243<4\).
For \(u_1\le u\le u_2\) and \(0\le n\le1/2\), one has
\(m/u\ge4871/5832>5/6,\ d\le2/7,\ b\le8/7\), so
\[
 \frac AL\le\frac{1+16n/49}{5/6+n/6}<\frac{14}{11}.
\]
Here \(h\le24/25\), and
\(u(2+3h^4)(14/11)^2
 \le(27/50)(2+3(24/25)^4)(14/11)^2<4\).
Both ranges now give \(\E_{\nu_n}S_2>u\E_{\nu_n}S_4\) by (B).
Together with the quadratic comparison and (A), this proves the theorem.


{\small
\begin{thebibliography}{9}
\bibitem{nishimori}
H.~Nishimori, Internal energy, specific heat and correlation function of
the bond-random Ising model, \emph{Prog. Theor. Phys.} 66 (1981), 1169--1181.
\href{https://doi.org/10.1143/ptp.66.1169}{DOI}.
\bibitem{kitatani}
H.~Kitatani, H.~Nishimori and A.~Aoki, Inequalities for the local energy
of random Ising models, 2007.
\href{https://arxiv.org/abs/cond-mat/0703199}{arXiv:cond-mat/0703199}.
\bibitem{okuyama}
M.~Okuyama and M.~Ohzeki, Some inequalities for correlation functions of
Ising models with quenched randomness, 2020.
\href{https://arxiv.org/abs/2004.05832}{arXiv:2004.05832}.
\bibitem{leinster}
T.~Leinster and M.~W.~Meckes, Maximizing diversity in biology and beyond,
\emph{Entropy} 18 (2016), 88.
\href{https://doi.org/10.3390/e18030088}{DOI}.
\bibitem{counter}
Y.~R.~Pei, Failure of Nishimori domination for cut energies in the fair
\(\pm J\) Ising model, 2026.
\href{https://doi.org/10.5281/zenodo.25026035}{DOI}.
\end{thebibliography}}
\end{document}